\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[final,hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{
 pdftitle={Signed subcube expansions and proper decision tree learning},
 pdfauthor={Nazeeh Abdul-Hadi},
 pdfsubject={Uniform learning of Boolean functions},
 pdfkeywords={Decision trees, membership queries, monotone functions, signed subcube expansions}}
\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\eps}{\varepsilon}

\newcommand{\vol}{\mathcal B}
\newcommand{\terms}{\mathcal P}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ind}{\mathbf1}

\title[Signed subcubes and decision trees]{Signed subcube expansions and\\proper decision tree learning}
\author{Nazeeh Abdul-Hadi}
\date{}
\begin{document}
\begin{abstract}
A linear combination of subcube indicators can vanish by
cancellation. We show that if it vanishes on an increasing
set of bounded positive certificate width, then short witnesses
of nonvanishing give a small cover by negative certificates.
We prove a weighted version by deleting one color of variables
at a time and taking finite differences on the remaining faces.

We give two deterministic membership-query learners producing
ordinary decision trees under uniform error. For a Boolean
combination of a fixed number of increasing DNFs of fixed width,
the time is polynomial in the dimension, inverse error and
sparsity of a signed subcube expansion. Neither representation
is given. For increasing targets with a hidden hierarchy of
bounded-width gates, we permit a gate to defer arbitrarily many
inputs if fixing the others leaves at most three of them relevant.
Their identities can depend on the fixing. This extends the
previous one-input guarantee. Our running time is polynomial
in the dimension, inverse error and target leaf bound when
the number of undeferred passages along a path is bounded and
the remaining small gates have at most logarithmic arity.
\end{abstract}
\maketitle

\section{Introduction}

A membership query asks for the value of an unknown Boolean
function on a word of the learner's choice. Suppose that an
ordinary decision tree with at most $s$ leaves computes the
function. Blanc, Lange, Qiao and Tan~\cite[Section~4]{Problem}
ask, in particular, whether one can learn such a target in
polynomial time when it is increasing. The error is measured on
the uniform cube. The hypothesis must be a single ordinary tree.
Its size may exceed $s$, and its output need not be increasing.
The algorithms here settle further cases of this question.
The unrestricted increasing case remains open.

Our first question concerns a weaker representation promise.
Each leaf in an ordinary tree corresponds to a subcube defined
by the answers on its path. Summing the indicators of the
positive leaves computes the function. What can be learned if
we only know that some linear combination of $M$ subcube
indicators computes it? The cubes may overlap and their
coefficients may have either sign. We use no information about
the magnitudes of the coefficients.

\subsection{An interpolation theorem}
Identify a bit string with its set of ones in a finite ground set
$V$. A cube fixes some set $H$ high and a disjoint set $Z$ low.
Write $[P,x]=\{y:P\subseteq y\subseteq x\}$. An upset $B$
is a family closed under taking supersets in $V$. Its positive
width is the maximum size of a minimal member, taken as zero
for the empty family. A point $Y$ outside $B$ gives the negative
certificate $V\setminus Y$. Setting all its positions low
excludes membership in $B$.

For an integer $a\ge1$, put
\[
                    c=4(a+1),\qquad Q(a)=c(c+10).
\]

\begin{theorem}[Signed interpolation]\label{th:interp}
Suppose $g$ is a linear combination of cube indicators over a
field, and vanishes on an upset $B$ of positive width at most $a$.
Let $A$ be any family such that for each $x\in A$ some $P\subseteq x$
of size at most $a$ has $g$ nonzero throughout $[P,x]$.
Assign arbitrary prices $w_i\ge1$ to the coordinates. Suppose
the displayed expansion satisfies
\[
                 \sum_{(H,Z)}\prod_{i\in H\cup Z}w_i\le M,
                    \qquad M\ge1 ,
\]
counting the summands with multiplicity. There is a family
$\mathcal D$ of points outside $B$ such that
\[
  \forall x\in A\ \exists Y\in\mathcal D:\ x\subseteq Y,
       \qquad
  \sum_{Y\in\mathcal D}\left(\prod_{i\notin Y}w_i\right)^9
                   \le (8M)^{Q(a)}.
\]
\end{theorem}

One can use the theorem without finding the expansion. For example,
take $A$ to be the complement of $B$ and $g$ its indicator. We
can take every $P$ empty. Each maximal point outside $B$ must
itself occur in $\mathcal D$. In the unweighted case this bounds
the number of maximal zeros of an increasing $a$-DNF in terms
of generalized monomial sparsity alone, with a polynomial bound
for fixed $a$. The ninth power will let us transfer costs from
unknown trees to strategies computed by a learner.

\subsection{Two learning results}
Every tree in this paper has a bit at a leaf and a coordinate
test at an internal node. Each occurrence of a repeated subtree
counts in the running time and the size. The learners are
deterministic, have error at most $\eps$ for $0<\eps<1$, and
include the time to write their output. Logarithms are binary
unless written $\ln$. We allow time to read the input numbers
in addition to the displayed bounds and may round the accuracy
down to a dyadic value. The bounds are for bit operations.

\begin{theorem}[Boolean combinations]\label{th:levels}
Let $f$ on $n$ variables be a Boolean combination of $q$ increasing
$k$-DNFs. The DNFs can share variables. Suppose $f$ has an exact
linear combination of at most $M$ cube indicators over a field.
For fixed positive integers $q,k$, there is a membership-query
learner taking time $\poly_{q,k}(n,1+M,1/\eps)$. It needs only
$n,\eps$ and $b=qk$ in addition to membership access.
\end{theorem}

In particular $M=s$ always suffices for an $s$-leaf target.
The theorem also gives small uniform-error trees on examples
where the minimum exact leaf count is superpolynomial in $n+M$.
It uses alternations along increasing chains. At each stage
only the last two alternation levels matter.

Our second application starts from a hidden expression for an
increasing function. Each input to a gate can itself be a function
of raw variables. We call an input position a \emph{slot}. Different
slots of the same gate are supplied by disjoint blocks. At some
gates we will distinguish a set of marked slots. The idea is to
decide which of several large blocks to inspect by first asking
questions in the other blocks.

\begin{definition}\label{def:syntax}
Fix integers $k\ge2$ and $d\ge3$. We use the expression rules
of~\cite{Width}. Every expression, including each intermediate
expression before substitution, must be increasing in its own
inputs.
\begin{enumerate}
\item Use any increasing function of at most $d$ inputs
as a small gate. This includes constants and literals.
\item Use any increasing $k$-DNF or $k$-CNF, of arbitrary arity,
as a width gate. Width refers to the number of positions in a
term or clause.
\item Substitute an expression for one input of another. Its
variables are disjoint from the remaining outer variables.
\item Test a dominant variable and give an expression for
each cofactor, with the low cofactor at most the high cofactor
pointwise. A variable is dominant when replacing $01$
by $10$ on it and any other variable cannot decrease the output.
The two branches may use the same variables.
\end{enumerate}
A set of marks at a width gate is allowed if every assignment
to the unmarked slots leaves at most three relevant marked
slots. A slot is relevant if changing it can change the value.
This condition is on the gate before substitution.
A path down the expression pays one for passing through an
unmarked slot of a width gate and zero for any other step.
At substitution, continue a path to the replaced slot into
the inserted expression. At a test, paths may go to the tested
variable or into either branch. The height is the maximum
payment, zero if there are no paths. Suppress constants at
inputs, irrelevant slots and identity substitutions.
\end{definition}

Thus an evaluated width gate can have arbitrarily many marked
inputs. For instance, on variables $x_i,y_i$ indexed by
$1\le i\le m$ let the answer be one if four or more $x_i$
are one, or if $x_i=y_i=1$ for some $i$. Mark all the $y_i$.
Every triple of marks can be relevant simultaneously, and no
four can. Section~\ref{sec:examples} iterates this example.

\begin{theorem}[Three simultaneous inputs]\label{th:three}
Suppose an increasing target on $n$ variables has a tree with
at most $s$ leaves and an expression of height at most $h$
under Definition~\ref{def:syntax}. Set
\[
\begin{split}
 a&=16k,\qquad D=2000aQ(a)(128+9\ceil{\log k}),\\
 L&=3\big(9D^{(k-1)h}\ceil{\log s}+\ceil{\log(2/\eps)}\big).
\end{split}
\]
There is a membership-query learner using $n,s,\eps,d,k$ in time
\[
                         2^{O(d+L)}\poly_k(n,s).
\]
The expression, height and marks need not be supplied. The time is
polynomial in $n,s,1/\eps$ for fixed $k,h$ and
$d=O(\log(2ns/\eps))$.
\end{theorem}

The previous learner of~\cite{Width} requires at most one
relevant mark after every fixing. With two or three, an
ordinary tree can depend on the order of testing them.
We represent the residual on the marks by coefficients of
its multilinear polynomial. We group the assignments on which
a coefficient changes, using Theorem~\ref{th:interp} to price a
fractional cover for each group. At the end we have either
a single remaining function or a choice of two that can be
resolved by one further predicate. A comparison against
a hidden raw decision tree bounds the costs even when that
tree interleaves the blocks.

\subsection{Related work}

Blanc et al.~\cite{BLQT} use influences and dynamic programming
to obtain almost-polynomial proper learning, with uniform
examples in the monotone case. The polynomial-time result
of O'Donnell and Servedio~\cite{OS} for fixed accuracy uses
a Fourier hypothesis. Wang~\cite[Theorem~1.1 and Appendix~B]{Wang}
gives a conditional obstruction for general targets. The monotone
influence and restriction obstructions in~\cite[Appendices~L
and~V]{Wang} concern specific search strategies. Neither the
representation in Theorem~\ref{th:levels} nor the structural
hypothesis in Theorem~\ref{th:three} follows here from the
leaf bound alone.

Generalized monomials are indicators of subcubes.
Chattopadhyay, Dahiya and Lovett~\cite[Theorems~1.8 and~4.22]{CDL}
relate approximate generalized sparsity to exact measures for
monotone functions and give a lower bound in terms of a
separating family. Their later report~\cite{CDL2} develops the
restriction method further. The earlier report contains the
monotone comparison we refer to. For a separating family of size
$N$ their Theorem~4.22 gives a lower bound of order
$\sqrt{\log N/\log n}$ on the logarithm of the approximate
generalized sparsity. In the special case of maximal zeros of
a monotone function of fixed positive width,
Theorem~\ref{th:interp} gives a lower bound of order $\log N$
up to an additive constant for the logarithm of one plus the
\emph{exact} generalized sparsity. Apply it to one minus the function.
The theorem also treats a separation task with arbitrary
values away from the specified intervals and upset. Liu~\cite{Liu} studies approximate
signed subcube representations for symmetric functions.

Blais et al.~\cite[Theorem~1.1]{Blais} give the representation
of a function with at most $q$ alternations as a parity of
$q$ monotone functions or its complement. We use the chain
construction in the direction starting at the bottom.
Bshouty~\cite{Bshouty} learns Boolean combinations of monotone
DNFs exactly using membership and equivalence queries.
Our use of bounded width gives membership access to all the
alternation thresholds. We need a further size argument to
write a single ordinary decision tree. For the enumeration
step we use the bounded-dimension transversal method
of Boros et al.~\cite{BGEK}. Elbassioni~\cite{Elbassioni}
gives examples where the two lists of extremal points together
are much smaller than the minimum exact tree size. A different use of transversal
structure, for exact learning from an unknown incidence graph
in the chordal bipartite case, appears in~\cite{Incidence}.

For the second application, small gates and dominant tests
come from~\cite{Substitution}. We use the recovery and auxiliary
input charges of~\cite{Width}, which in turn use the crossing
rule for modules~\cite{Bioch}. A separate result~\cite{Graph}
removes the height bound entirely in the width-two case.
Theorem~\ref{th:three} concerns competition at higher widths.
We will indicate where each of these ingredients applies.

\section{Interpolation by deleting one color}\label{sec:interp}

An elementary observation about a linear combination will do
the work of handling cancellations. All coordinates in the next
lemma are in a ground set $U$.

\begin{lemma}\label{le:coefficient}
Let $Y$ be inclusion-maximal among the points where $g$ is nonzero.
There is a summand with pins $(H,Z)$ satisfying
\[
                         Z\subseteq U\setminus Y\subseteq Z\cup H.
\]
If every summand uses at most $t$ positive pins and the number
of summands is at most $M$, there are at most $M2^t$ choices for
$Y$. If each summand has product of prices at most $M$,
then $\prod_{i\in U\setminus Y}w_i\le M$.
\end{lemma}
\begin{proof}
Write $N=U\setminus Y$. The mixed difference
\[
                 \sum_{A\subseteq N}(-1)^{|A|}g(Y\cup A)
                       =g(Y)
\]
is nonzero. Some summand contributes to it. Its negative pins
must avoid $Y$. If a coordinate of $N$ were unpinned, the
summand's values on pairs differing just there would cancel.
This proves the inclusions over any field. For the count, specify
the summand and the subset of $H$ that is missing. For the price
use $w_i\ge1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:interp}]
Choose a positive integer $\ell$ with $4M\le 2^\ell\le8M$. In particular the
number of summands is at most $M$. Put $t=c\ell$.

Color each coordinate independently and uniformly with one of
$c$ colors. Call a color good if every summand with at least
$t$ positive pins uses that color among its positive pins.
For each color the probability of failure is at most
\[
                         M(1-1/c)^t\le M2^{-\ell}\le1/4 .
\]
Fix a coloring with at least $3c/4$ good colors. The choice of
coloring is only for a counting argument.

For a good color $j$, pin all its positions low. Write $U_j$ for
the other positions. Every surviving summand has fewer than $t$
positive pins. Make a list of all maximal nonzero points in
this restriction. Lemma~\ref{le:coefficient} gives at most
$M2^t$ entries. Each listed point $Y_j$ has
\[
                         \prod_{i\in U_j\setminus Y_j} w_i\le M .
\]
The deleted positions are excluded from this product.

Choose more than $a$ of the good colors and one listed point
for each chosen color. Regard each point as a subset of $V$,
with the deleted bits still absent. Form $Y$ by keeping all
positions that appear in all but at most one of the chosen
points. Every set of at most $a$ positions of $Y$ occurs together
in some $Y_j$. Consequently $Y$ cannot contain a minimal member
of $B$, since $g(Y_j)\ne0$. Also, every position missing from
$Y$ is missing from at least two chosen points. Only one
color can delete that position. Thus
\[
        V\setminus Y\ \subseteq\ \bigcup_{j\ \mathrm{chosen}}
                                     (U_j\setminus Y_j),
       \qquad \prod_{i\notin Y}w_i\le M^c .
\]

These combined points cover $A$. For $x\in A$ choose a witness
$P$ from the statement. Discard from the good colors all those
meeting $P$, leaving at least $3c/4-a>a$. On each remaining
color $j$ we have $P\subseteq x\cap U_j\subseteq x$, so
$g(x\cap U_j)\ne0$. Extend this word to a listed maximal
point on that face. Each position of $x$ is then present
except possibly on its own color. The combined $Y$ contains $x$.

Finally, allowing an omitted color as an extra choice, the
claimed total cost is at most
\[
        (M2^{c\ell}+1)^c(M^c)^9
           \le ((8M)^{c+1})^c(8M)^{9c}=(8M)^{Q(a)}.
\]
\end{proof}

\begin{proposition}\label{pr:linear}
Under the assumptions of Theorem~\ref{th:interp} with unit
prices, at most $(8M)^{20(a+1)}$ points of $A$ can be maximal
in the complement of $B$.
\end{proposition}
\begin{proof}
Use the coloring and $\ell,t$ from the theorem. Fix such a
point $x$. Use all good colors except those meeting its witness
$P$. For each retained color $j$ take a maximal point $Y_j$
as before. Record this color and just the index of the summand
given by Lemma~\ref{le:coefficient}, with surviving pins
$(H_j,Z_j)$. Since $x\cap U_j\subseteq Y_j$, none of the
sets $Z_j$ meets $x$.

If $i\notin x$, take a positive term of $B$ in $x\cup\{i\}$.
It contains $i$ by maximality and $x\notin B$. Every retained
color missing this term has $i\in U_j\setminus Y_j$.
Indeed $Y_j$ contains the rest of the term and is outside $B$.
There are at least $3c/4-2a\ge c/4$ such colors. Hence if $i$
is not already recorded in the union of the $Z_j$, it belongs
to at least $c/4$ of the $H_j$. The sum of sizes of the latter
sets is at most $ct$, so at most $4t$ coordinates can have
this property. Specifying which of these are missing recovers
$x$ exactly. There are at most
\[
             (M+1)^c 2^{4t}\le(8M)^{5c}
\]
possible records, including the choice of omitted colors.
\end{proof}

\begin{corollary}\label{co:exact}
Suppose an increasing $a$-DNF has an exact expansion of at
most $M$ subcube indicators. Its number of maximal zeros is
at most $(8(M+1))^{20(a+1)}$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{pr:linear} to the indicator
of the zero set as in the introduction. Subtraction from one adds
at most one summand.
\end{proof}

A bound independent of $a$ would be false. The OR of $j$ disjoint
terms of length $a$ has $a^j$ maximal zeros and the indicator
of its complement is a sum of $2^j$ signed products by expansion.

\section{Alternation levels and a first learner}\label{sec:alt}

We first give the common stopping argument for both learners.
An evaluation strategy predicts an answer immediately before
each test. Questions repeated on the same path are answered
from a record with no additional test. All charges refer to
wrong predictions on fresh raw bits.

\begin{lemma}\label{le:tail}
Suppose every path stopped at $l$ tests, including any unfinished
path, incurs at most $b$ mistakes. On a uniform input the
probability of being unfinished at $l$ is at most
$2^b(3/4)^l$. In particular $l\ge3(b+\ceil{\log(2/\eps)})$
suffices to bound this probability by $\eps/2$.
\end{lemma}
\begin{proof}
Fresh answers are independent fair bits, conditional on all
previous answers. Pad early stops with independent fair indicators
of mistakes. The resulting number $Z$ of mistakes is binomial
with parameters $l,1/2$. The probability of $Z\le b$ is at most
$2^b\mathbb E[2^{-Z}]=2^b(3/4)^l$. Use $(3/4)^3<1/2$.
\end{proof}

Consider an arbitrary restriction of the target of
Theorem~\ref{th:levels}, and write $f$ again for the remaining
function. Along any increasing chain it changes at most $q$
times, since each of the $q$ underlying predicates can change
at most once. For each remaining word $x$ define $r(x)$ as
the maximum number of changes on a chain from $\varnothing$ to
$x$. This function is increasing, and its parity is the
difference of $f(x)$ and $f(\varnothing)$ modulo two. Write
$t$ for its maximum. If $t=0$ return the bottom value.

\begin{lemma}\label{le:levels}
For $1\le j\le t$ the predicate $[r\ge j]$ is an increasing
$b$-DNF, $b=qk$. Its minimal terms can be found for all $j$ by
membership queries on the words with at most $b$ ones in the
remaining coordinates.
\end{lemma}
\begin{proof}
On a witnessing chain retain a term for each underlying DNF
that becomes true, choosing at its first true point. This includes
predicates initially true. All later points on the chain still
contain the chosen term. Intersect every point with the union
of these at most $q$ terms. All underlying values on the
chain are preserved, since removing ones cannot create a new
satisfied term. This proves the width assertion. Restrictions
of the underlying DNFs have the same width bound.

For the search, compute $r$ by increasing cardinality on the
small words. A chain can be refined to single-coordinate
increments without losing any change. Thus $r(z)$ for $z\ne
\varnothing$ is the maximum over $i\in z$ of
\[
       r(z\setminus\{i\})+
           \ind[f(z\setminus\{i\})\ne f(z)] .
\]
The recurrence adds at most one to the maximum on predecessors.
A minimal member of $[r\ge j]$ therefore has value $j$.
The width proof ensures that the search suffices.
\end{proof}

\begin{proposition}\label{pr:levels}
When $t>0$, there are at most $(8(M+1))^{20(b+1)}$ maximal points of
level $t-1$. They can be listed in time polynomial in $n,1+M$
for fixed $b$.
\end{proposition}
\begin{proof}
Set $A=\{r=t-1\}$ and $B=\{r=t\}$. For any $x\in A$ take a
minimal witness of $r\ge t-1$ in $x$, taking the empty set
if $t=1$. The whole interval from this witness to $x$ lies in
$A$. In the given field set $g=f-f(\mathrm{top})$, where
$\mathrm{top}$ is the all-ones word. It vanishes throughout
$B$ and is nonzero throughout $A$. Restricting a cube keeps
a cube or kills it. Hence the new expansion has at most $M+1$
summands. Every extension of a point of $A$ outside $B$
stays in $A$. Apply Proposition~\ref{pr:linear}.

To list the points, fix each minimal witness for the lower level
high in turn. List all maximal zeros of the upper predicate
under these pins. They are precisely the maximal points of
$A$ containing this witness. There are at most
$\sum_{i=0}^b\binom ni$ witnesses. Each listing uses the
bounded-width maximal independent set algorithm~\cite{BGEK},
with at most the stated number of outputs. One may also use the
elementary enumeration in~\cite[Section~2]{Width}. Merge duplicates.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:levels}]
At the start of a stage compute the two levels and the maximal
points of $A$ as above. Keep a list of their complementary
zero masks. Discard a mask on seeing a one inside it. Continue
while some top-level positive term is still possible and the
list is nonempty. Every retained mask hits every possible
top-level term at an untested position. Thus some untested
position belongs to at least a $1/b$ fraction of the remaining
masks. Probe such a position, predicting zero. On a mistake
the size of the list decreases by at least this fraction. This
gives at most
\[
               1+b\ln\big((8(M+1))^{20(b+1)}\big)
\]
mistakes at the stage, by considering the list just before
the last mistake.

Restart on the remaining subcube. The maximum possible number
of changes strictly drops. Indeed an increasing chain still
making $t$ changes would have to pass through all $t+1$
old levels, since each change strictly increases $r$.
If no top term remains possible it cannot reach the top level.
If every mask is discarded it cannot include any point of $A$.
The redefinition of levels on restarting is important for this
argument. Thus the whole evaluation uses at most $q$ stages
with nonconstant restrictions.

Unfold from the root to depth $l$ by making two independent
copies at each test. A leaf still unresolved at the cutoff is
labeled zero. No target value is used at prediction time. One
can try depths $1,2,4,\ldots$ capped at $n$, with depth zero for
$n=0$. Stop as soon as the unresolved mass, computed by counting
the unfinished leaves of depth $l$, is at most $\eps$.
Lemma~\ref{le:tail} bounds the first successful trial depth by
$O_{q,k}(\log(2+M)+\log(1/\eps))$. The total number of nodes
constructed in all trials and the work per node are polynomial
in the claimed parameters. The algorithm does not need $M$.
\end{proof}

\section{Recovering the marked hierarchy}\label{sec:recover}

We turn to Theorem~\ref{th:three}. We recall the required results
on recovery in some detail because changing the cost of a slot
can matter when the learner recovers an expression different
from the original one.

For an increasing function write $\terms_b$ for the family of
minimal sets whose positions fixed to $b$ force $b$.
These are called terms of sign $b$. A minimal true support is
a term of sign one, and the complement of a maximal false support
is a term of sign zero. An ordinary leaf contains at most one
such extremal word, by closure of a subcube under meet and join.
Thus the total number of terms is at most $s$ for the given target
and for every restriction of it. To get the terms of a restriction,
discard terms conflicting with the assignment, erase the pinned
positions, and minimize within each sign. Indeed, a term of the
restriction lifts to a full term by adding favorable pins and
minimizing. None of its free positions can disappear by minimality.
Terms of disjoint substitution are obtained by replacing a required
slot by any term of that sign in the corresponding block
\cite[Section~2]{Substitution}.

A module is a nonempty set of positions such that, on fixing
its exterior, all nonconstant sections are the same. Write $f_M$
for this common function on a module $M$ of relevant positions
and $f/M$ for the quotient using a single representative for it.
Both factors are restrictions up to renaming. For the quotient,
choose an edge inside the module on which the common function
changes, retaining just the changing bit. For an actual relevant
input one can choose an edge in that direction.

\begin{proposition}\label{pr:recovery}
In time $2^{O(d)}\poly_k(n,s)$, membership queries suffice to
recover an exact expression, complete signed lists at its gates
and a marking with height at most $(k-1)h$.
\end{proposition}
\begin{proof}
Use the recovery algorithm of~\cite[Sections~2--3]{Width}.
The expression grammar is unchanged. The algorithm uses
verified module splits, dominant tests, small gates and, on the
remaining irreducible gates, bounded-width enumeration with a
cap on the number of terms. Its identification guarantee is
independent of the marking. We check here the two changes
needed in passing the height bound to the recovered expression.

First, to exclude a set of marks, it suffices to exhibit four
simultaneously relevant marks. For each of the four choose a
positive and a negative term meeting just at that mark. They
pin the other positive positions high and the other negative
positions low. Test consistency of the four prescriptions on
the unmarked slots only. If there is a consistent choice, set
the unmarked slots accordingly. Each pair can be completed
separately on the remaining marks to give a pivotal edge. In
the converse direction shrink the two ends of each witnessing
edge to terms. The terms share just the changed coordinate and
their prescriptions agree outside the marks. The test uses a
fixed power of the list lengths. Admissibility passes to subsets
of the marks and to all restrictions.

Second, recall the auxiliary charge in~\cite[Section~3]{Width}.
Orient a width gate by a sign $b$ with all terms of that sign
of length at most $k$. For every relevant slot $i$ define
\[
        \lambda_i=\max\{|C|-1:C\in\terms_b,\ i\in C\},
\]
and charge $\lambda_i$ on an unmarked slot, zero on a mark.
These charges add along a path. Their
maximum over paths to any input starts at most $(k-1)h$.
Restriction can only reduce the term lengths. At a bare width
gate split by a module $M$, retain the marks in each factor
and also mark the representative in the quotient when the
module contains a mark. For the inner factor take an active
exterior. For the quotient use a pivotal edge in a marked
position inside $M$ when one is present. Thus each of the two
markings is allowed by restriction. This replaces the use of
the one-mark condition in the factorization proof.
For $i\in M$ the two values of $\lambda$, at $i$ inside and
at the representative outside, sum to the original $\lambda_i$
by disjoint term substitution. The paid charges in the factors
need only sum to at most the original charge. Indeed, the
representative costs zero when $M$ contains a mark, and
otherwise its charge
can be subtracted from every inner budget.

For clarity, the rest of the factorization lemma
of~\cite[Section~3]{Width} uses only restriction, this bare-gate
step, and zero charges at small gates and tests. Nested and
disjoint substitutions pass the budgets by addition. Crossing
modules are handled by taking their union and factoring with an
AND or OR on the pieces, by the Three Modules Theorem
\cite{Bioch,Width}. The dominant-test step passes the maximum
representative charge from the branches using the module.
A test inside a proper nonsingleton module gives a binary AND
or OR at the boundary. These steps are unchanged. At a recovered
irreducible width gate there is no singleton term of either sign,
since such a slot would be dominant. An unmarked position hence
has inherited budget at least one. These arguments yield the
claimed ordinary height bound for some marking of the recovered
expression.

For an effective choice, evaluate incoming heights by first
evaluating the inserted block of a substitution and using
its height in the outer expression. Take maxima at tests and
small gates. At a width gate let $u$ be the largest incoming
height. The outgoing height is $u$ if the slots attaining it
can all be marked, and $u+1$ otherwise. One may insert marks
greedily in nonincreasing order of incoming height while
preserving admissibility. The update is a minimum of
nondecreasing functions and is nondecreasing. Hence the local
choices suffice also when a binding is used in both branches.
\end{proof}

\section{Comparisons with the hidden tree}\label{sec:compare}

\subsection{Costs and plans}
A cherry is a test both of whose children are leaves. Let $V(F)$
be the minimum number of cherries of an exact tree computing $F$,
zero for constants. On live (nonconstant) functions $V$ is
positive and $2V(F)\le s$ for an $s$-leaf tree. We use the
following notation from~\cite[Section~5]{Substitution}. Put
$U_b(c)=\ind[c=b]$ on constants. For live $F$ set
\[
 U_b(F)=\min\left(2V(F),\
    \min_{i\ \mathrm{relevant}}\big(U_b(F_{i=0})+U_b(F_{i=1})\big)
                    \right).
\]
All three costs are nonincreasing under restriction.
For $V$, pruning cannot create a cherry without removing a
subtree containing at least one. For $U_b$, one can stop at
an internal node and pay twice the cherry minimum there.
Restricting such a computation only reduces its cost. In
particular a newly constant function costs at most one.
On live functions $V\le U_b\le2V$, and $U_b=1$ exactly for
a subcube as the $b$-fiber. Define
\[
           \vol(F)=V(F)^7 U_0(F)U_1(F).
\]

A plan works to a common horizon and predicts each fresh bit.
A call interrupted within a block must respect the same bound
as a completed call. A plan of scale $\sigma\ge1$ and integer
fee $K$ makes at most $\sigma K$ mistakes on any prefix through
the horizon. The required fee invariant is
\begin{equation}\label{eq:fees}
 K=0\quad\text{on constants},\qquad K=1\quad(V=1),\qquad
                  2^{K+6}\le\vol(F)\quad(V\ge2).
\end{equation}
In particular $2^K\le V^9$ for $V\ge2$. The learner computes
fees, never the minima defining $V$ or $U_b$.

We recall the following prior steps that we use with the same
hypotheses as in~\cite[Sections~4--6]{Width}.
\begin{enumerate}
\item A live function of cherry minimum one is a chain.
Recognition repeatedly takes a bit with a constant cofactor,
proceeding to the live cofactor, until a literal remains or the
test fails. Every restriction of a chain is a chain or constant.
Predict continuation at each step to incur at most one error.
A designated cube fiber can be given cost zero by predicting
its pins.
\item A dominant block test with possibly overlapping cofactor
supports and a disjoint gate on at most $d$ inputs preserve
\eqref{eq:fees} at the largest incoming scale. For the dominant
rule the tested block is disjoint from the remaining inputs.
For the small gate, the decision procedure interleaves chain
prefixes and requests for nonchain blocks. The comparison pays
each raw mistake on a chain and each nonchain request at most
the maximum scale times its fee. This is the scaled use of
\cite[Propositions~6.3 and~7.4]{Substitution}. The work is at
most $2^{O(d+l)}\poly(n,s)$ at horizon $l$.
\item If the set of exterior raw assignments making a block $J$
pivotal in $F$ is nonempty and is not a cube, then
$2\vol(J)\le\vol(F)$ by~\cite[Lemma~7.2]{Substitution}.
If two disjoint blocks can each be exposed separately while
leaving both free, the sum of their cherry minima is at most
$V(F)$ by~\cite[Section~7]{Width}.
\item A live increasing $k$-DNF on disjoint blocks of scales
at most $\sigma$ has an ordinary evaluation plan costing at most
\begin{equation}\label{eq:plain}
             2k\big(9\log(2kV(F))+2\big)
\end{equation}
in units of $\sigma$, given both term lists
\cite[Section~6]{Width}. In this rule the computed bound is
$2k(\ceil{\log W}+1)$, with $W$ a sum of negative term prices.
A disjunction of literals predicts zero on every bit, paying
only on a one. Other blocks pay their fee regardless of answer.
The bound uses $\sum_{N\in\terms_0}\prod_{i\in N}U_0(J_i)
\le2kV(F)$, with $J_i$ the blocks. We will use this plan
as a terminal operation.
\end{enumerate}

\subsection{A tree on logical inputs}

Consider a live increasing gate on disjoint nonconstant blocks.
Designate some blocks of cost $V_i=V(J_i)$ as strong, leaving
all other positions as single bits. This designation is for
the next proof, which compares with arbitrary raw interleavings.

\begin{lemma}\label{le:weighted}
If the logical positive width is at most $b$, there is an exact
logical tree for the gate satisfying
\begin{equation}\label{eq:volume}
 \sum_{\ell:\,\mathrm{label}(\ell)=0}
    \prod_{i\ \mathrm{strong\ tested\ on\ }\ell} V_i
                      \le b V(F).
\end{equation}
There is also a tree, without a width hypothesis, on which
every path has product at most $V(F)$. In each assertion one
can avoid repeated tests and irrelevant queries.
\end{lemma}
\begin{proof}
Take a raw tree with a minimum number of cherries. Suppress
irrelevant tests, repetitions and queries at constant nodes.
At a node keep a logical variable for every relevant block
still live. Partly restricted blocks are independent. Write
$v$ for the number of cherries of the current raw subtree and
$u$ for the current minimum inside the block being queried.

If some cofactor of this block is live, sum the minima $u_j$
over the live cofactors. This sum is at least $u$, by putting
optimal cofactor trees on the two sides of the query. Each
live block cofactor leaves the same logical gate with both
answers possible, and the corresponding raw children have
a total of at most $v$ cherries. There is a live child with
cherry count $v_j$ for which
\[
                        v_j u\le v u_j .
\]
Take it without a logical query. In the inductive estimate
for that child it suffices to multiply by $u/u_j$ to restore
the old weight. This ratio is at least one, and the block
can be tested logically at most once on each path. The step
works for the sum and for the individual path bound.

Otherwise the question is on a single bit, or finishes a block
of current minimum one. Retain both answers as a logical query,
simplifying the gate. The individual path estimate follows
immediately by induction on the live children, since their
cherry counts are at most $v$. A constant answer at the next
node has empty remaining product one and $v\ge1$.

For the sum estimate, use the current logical width as the
factor at each nonconstant node. Width cannot increase.
When both children are live add the inductive bounds. When
one child is a zero leaf and the other is live, every positive
term requires the current position. The width on the continuing
side drops by at least one, paying for the extra zero leaf since
that side has at least one cherry. A one leaf adds nothing. At
a cherry exactly one of the leaves is zero. These are all cases.
\end{proof}

\section{Detecting a change on the marked inputs}\label{sec:phase}

Consider one recovered width gate computing $F$ on disjoint
blocks. Use the invariant~\eqref{eq:fees} for its input plans.
Write $v=V(F)\ge2$ and $r$ for the local height. Constants
and chains have already been handled. At a recovered width
gate the arity exceeds $d\ge3$, so not all positions can be
marked and $r\ge1$. Move the marked chains to the unmarked
side, as we can run them at scale one. Let $Y$ be the remaining
marks and $X$ the side slots. All $i\in Y$ satisfy $V_i\ge2$.
The side plans cost at most $D^{r-1}K_i$ mistakes and those on
$Y$ cost at most $D^r K_i$. It is enough to consider a positive
$k$-DNF. For a $k$-CNF, complement every raw input and the output
and use the dual gate on the dual blocks. This exchanges $U_0$
and $U_1$, preserves the invariant and the marks, and reverses
the corresponding predictions.

We use the same notation at a stage after some slots have
been assigned and the gate simplified. Remove irrelevant positions.
The remaining composition is a restriction of the original one,
so $v$ remains an upper bound. For $x\subseteq X$, write $f_x$
for the logical function on $Y$ obtained at $x$. Let $u=f_X$
be the upper table and $T=\supp u$ its set of relevant inputs.
For $S\subseteq Y$, $|S|\le3$, use the ordinary integer coefficients
\begin{equation}\label{eq:coeff}
 c_S(h)=\sum_{y\subseteq S}(-1)^{|S\setminus y|}h(y),
 \qquad g_S(x)=c_S(f_x)-c_S(u).
\end{equation}
In particular $c_\varnothing(h)=h(\varnothing)$. These are
coefficients of the real multilinear polynomial in $0,1$ variables.
A term using an irrelevant variable has coefficient zero.

\begin{lemma}\label{le:interval}
A nonconstant increasing table with at most three relevant
inputs has nonzero coefficient on its support. Suppose $l\le u$
have the same support of size at most three and the same coefficient
on that support. Every $h$ between them having this same support
and coefficient equals one of $l,u$.
\end{lemma}
\begin{proof}
Constants and a single relevant variable are immediate. On two
there are AND and OR with coefficients $1$ and $-1$.
On three, AND and OR have coefficient $1$ and majority has
coefficient $-2$. The six other tables are permutations of
\[
                   y_1(y_2\lor y_3),\qquad
                   y_1\lor(y_2 y_3),
\]
all with coefficient $-1$. Indeed, a positive singleton makes
the function an OR with an increasing function on the two
remaining variables. A singleton of the opposite sign is dual.
With neither kind of singleton all singletons are false and all
pairs are true. The six tables with coefficient $-1$ accept three
or five words, so no three distinct ones form a chain.
\end{proof}

Call an outcome $h=f_x$ \emph{compatible} if it has support $T$
and the same coefficient on $T$ as $u$. For constant $u$ we
require equality. Write $K(S)=\sum_{i\in S}K_i$, with
$K(\varnothing)=0$.

\begin{lemma}\label{le:discriminate}
For any incompatible $h=f_x$ of support $J$ there is an
$S\in\{T,J\}$ with
\[
          g_S(x)\ne0,\qquad K(S)\ge\max(K(T),K(J)).
\]
Conversely, compatibility implies that $g_T(x)=0$ and
$g_S(x)=0$ whenever $S$ is not contained in $T$.
\end{lemma}
\begin{proof}
If the supports are equal the coefficient on $T$ distinguishes
the tables. Otherwise a support not contained in the other one
gives a nonzero coefficient in just its own function by
Lemma~\ref{le:interval}. For comparable supports use the larger.
For incomparable supports choose the more costly. The converse
follows from the definition and irrelevance.
\end{proof}

Let
\[
             E(x)=\ind[f_x=u],\quad
             A_S=\{x:g_S(x)\ne0\},\quad
             a=16k,\quad Q=Q(a).
\]
Here $E$ is an increasing predicate. It suffices that $f_x$
accept each minimal true support of $u$. Each such requirement
is an increasing $k$-DNF in $x$, and there are at most eight
requirements. Write $\mathcal S$ for the sets $S$ with
$|S|\le3$ and $A_S\ne\varnothing$ that equal $T$ or are not
contained in $T$. By Lemma~\ref{le:discriminate} this collection
is empty exactly when all outcomes are compatible.

\subsection{Computing finite sets without enumerating the cube}

At a specified word $y$ on the marks, we have the two lists
for $x\mapsto f_x(y)$ by restriction. Call this predicate a
row. To list the maximal members of $A_S$, try the patterns of
truth values of the at most eight rows in~\eqref{eq:coeff}
that give nonzero difference. For each row prescribed zero,
choose one maximal zero. Intersect the chosen words on $X$,
starting from all of $X$, and test the one requirements there.
This suffices since increasing the side word to the intersection
preserves all true rows and keeps all prescribed zero rows
false. Retain only maximal results. Each list needs at most
$2^8s^8$ candidates. The negative terms of $E$ are obtained by
merging and minimizing the negative lists at the minimal true
supports of $u$. These steps need no enumeration of $2^Y$.
There are at most $\sum_{j=0}^3\binom{|Y|}j$ indices to consider.

\subsection{The aggregate estimate}

For a side block set $p_i=0$ if its zero fiber is a cube,
and $p_i=K_i$ otherwise. A cube zero fiber means that the
increasing block is a disjunction. For each $S\in\mathcal S$
cover the maximal members of $A_S$ by the negative terms of $E$.
A term $N$ covers $x$ when $N\cap x=\varnothing$. A fractional
cover assigns nonnegative multiplicities $\alpha_{S,N}$ with
sum at least one on the terms covering each required point.
Use cost $2^{p(N)}$ for a term, with
$p(N)=\sum_{i\in N}p_i$. Denote by $F_S$ the minimum fractional
cost. Every required point lies outside $E$.

\begin{theorem}\label{th:aggregate}
For any covers of costs at most $2F_S$, we have
\begin{equation}\label{eq:aggregate}
 W=\sum_{S\in\mathcal S} 2^{Q K(S)}
             \sum_{N\in\terms_0(E)}\alpha_{S,N}2^{p(N)}
                           \ \le\ (2048kv)^{9Q}.
\end{equation}
\end{theorem}
\begin{proof}
Use the following restrictions only for comparison.
Replace every side disjunction by a single bit. For each
other side chain choose a minimal positive term of length
at least two. Pin the exterior of that term low and all but
two bits of the term high. This leaves the AND of two bits
because a proper subset of the term is insufficient.
Call these chains weak. Strong blocks are all marks and
all nonchain side blocks. These remain intact. The side space
now uses one bit per strong side block or disjunction, and
two individual bits for a weak slot. The logical positive
width is at most $2k$.

Use the comparison tree in~\eqref{eq:volume}. Write $I_\ell$
for the marked questions at a zero leaf $\ell$, and $b_\ell$
for the product of $V_i$ over the strong side questions there.
Let
\[
     M_S=\sum_{\ell:\,S\subseteq I_\ell} b_\ell ,
               \qquad V_S=\prod_{i\in S} V_i ,
\]
using zero leaves only. For each nonzero difference in
$\mathcal S$ there is at least one contributing leaf, as we
verify below. The sum bound gives
\begin{equation}\label{eq:moment}
              \sum_{S\in\mathcal S} M_S V_S\le16kv .
\end{equation}
For any set $I$ of queried marks put
$W_j(I)=\sum_{S\subseteq I,\ |S|\le j}V_S$.
Then $W_j(I)\le2^j V_I$ by induction on $|I|$.
This is immediate for $j=0$ or $I=\varnothing$.
For $i\in I$ put $I'=I\setminus\{i\}$. For $j>0$,
\[
 W_j(I)=W_j(I')+V_i W_{j-1}(I')
       \le (2^j+V_i 2^{j-1})V_{I'}\le 2^j V_I ,
\]
since $V_i\ge2$. Applying this with $j=3$ at each zero
leaf and using~\eqref{eq:volume} proves~\eqref{eq:moment}.

In the doubled side space let $\pi$ map each pair of weak bits
to its AND and keep all other coordinates. Write the gate
function as one minus the sum of its zero-leaf indicators.
On taking the coefficient in~\eqref{eq:coeff}, a leaf gives
zero unless all positions in $S$ were queried. Otherwise
it contributes a scalar times its side subcube indicator,
possibly with scalar zero. The initial constant disappears
from the difference even when $S$ is empty. Subtracting the
coefficient at the upper word costs at most one further cube.
Since $\pi$ is onto, $g_S\circ\pi$ is nonzero somewhere.
Thus $M_S\ge1$ and this is a signed expansion of total charge
at most $2M_S$, with prices $V_i$ at strong side slots and
one at the other bits.

The predicate $E\circ\pi$ has positive width at most $16k$.
At a point of $\pi^{-1}(A_S)$ retain, for each of the at most
eight rows of~\eqref{eq:coeff} that is true, one witnessing term
of size at most $2k$ in the doubled space. Every row has its
value preserved from this union up to the point. In particular
$g_S\circ\pi$ stays nonzero on that interval and it vanishes
where $E\circ\pi=1$. Theorem~\ref{th:interp} gives covering
points $z$ outside $E\circ\pi$ with total cost at most
$(16 M_S)^Q$.

The zeros of $\pi(z)$ force $E$ false. Shrink them to a negative
term. If $w$ weak pairs in $z$ have AND zero, assign this term
multiplicity $2^{-w}$, adding multiplicities on repetitions.
To prove coverage, lift an original $x\in A_S$ by choosing $01$
or $10$ independently and uniformly at each weak zero, using
$11$ at each weak one. The lifted point is always covered.
For a fixed $z$ the chance of lying below $z$ is at most
$2^{-w}$, and is zero unless the resulting negative term
covers $x$. The union bound proves the required fractional
inequalities. The multiplicity cancels the factor of at most
$2^w$ for weak slots in the price. Disjunctions contribute
one, and each remaining factor is at most $V_i^9$ by
\eqref{eq:fees}. Hence $F_S\le(16 M_S)^Q$.

Finally $2^{QK(S)}\le V_S^{9Q}$. Applying~\eqref{eq:moment},
\[
 W\le 2\sum_{S\in\mathcal S}(16M_S)^Q V_S^{9Q}
       \le 2\left(16\sum_{S\in\mathcal S}M_S V_S\right)^{9Q}
       \le(2048kv)^{9Q}.
\]
This proves the theorem.
\end{proof}

\begin{lemma}\label{le:fractions}
The factor two in Theorem~\ref{th:aggregate} can be obtained
using integer arithmetic in polynomial time.
\end{lemma}
\begin{proof}
For a system on $m>0$ points set $q=4\max(1,\ceil{\log m})$.
Give each point one unit of mass. Select the term maximizing
currently covered mass divided by cost, count $1/q$ of a
copy and halve the mass at each covered point. After its
$q$th hit set that point's mass to zero. Stop at zero total
mass. At most $mq$ selections suffice and the cover is feasible.

Let $F_S$ be the optimum. If total mass is $R$, the sum of
covered masses with the optimal multiplicities is at least
$R$. Thus the chosen term of cost $z$ covers at least $zR/F_S$.
In particular $z\le F_S$, and total mass falls by a factor
at most $\exp(-z/(2F_S))$. Just before the last selection
it is still at least $2^{1-q}$. The total cost including that
selection, before division by $q$, is therefore at most
\[
          \big(2\ln m+2(q-1)\ln 2+1\big) F_S\le 2q F_S ,
\]
using $\ln m\le q(\ln 2)/4$.
Scale the initial masses by $2^{q-1}$ so that all updates use
integers. Price exponents are sums of polynomially many
logarithmic fees. The denominators used to combine the different
systems divide the product of their quotas and have polynomial
bit length.
\end{proof}

\section{Evaluating a width gate}\label{sec:schedule}

We describe the instructions and their cost at one width gate.
The charges in this section for side operations are in units
of $D^{r-1}$ mistakes. A requested mark uses units of $D^r$.
The comparison quantity
\[
                  C=\floor{\log\vol(F)}-6
\]
is for the proof only. It is at least three and satisfies
\begin{equation}\label{eq:C}
               9\log v<C+7,\qquad C\le9\log v-4.
\end{equation}
We seek an integer fee at most $C$ and at least one.

\subsection{The preliminary check}

\begin{lemma}\label{le:unique}
At most one mark can have $2V_i>v$. A mark of fee $C$ must
be such a mark, with a cube as its enabling set in raw coordinates.
\end{lemma}
\begin{proof}
Consider any two marks. If they are ever relevant together
after fixing all side slots, take such a fixing. The residual
has a nonzero coefficient on its support by Lemma~\ref{le:interval}.
Every logical tree for it has a path reading that support.
This follows by expanding in leaf indicators, since any omitted
position kills the coefficient of a leaf. Apply the path part of
Lemma~\ref{le:weighted} with all surviving blocks strong. We
obtain $V_i V_j\le v$. Since both costs are at least two neither
exceeds $v/2$. If the marks are never relevant together, expose
each with the other free, by first fixing the side slots and then
any other marks. Disjoint additivity from Section~\ref{sec:compare}
gives $V_i+V_j\le v$.

By restriction no marked fee exceeds $C$. If $V_i\le v/2$ then
$2\vol(J_i)\le\vol(F)$ since $\vol(J_i)\le4V_i^9$ and
$\vol(F)\ge v^9$. The same conclusion holds when the enabling
set is not a cube by the prior hull estimate. Either inequality
gives $K_i\le C-1$.
\end{proof}

If there are marks, choose one of largest computed fee.
When its enabling set is a cube, check the required pins
predicting agreement. On success run that mark alone. On
the first failure pay one side charge and run a common plan
with the chosen mark fixed low, keeping the old raw answers
for replay. This is correct because the function no longer
depends on this mark off its enabling set. Otherwise omit
the preliminary check. All marks on the ordinary plan after
this step have fees at most $C-1$.

For completeness, the cube test of~\cite[Section~7]{Substitution}
takes the logical pivotal assignments, given as a union of the
subcubes from opposite terms meeting just at the selected mark.
Compute their smallest containing subcube by keeping the common
pins. The enabling set is the intersection of an upset and
a downset on the other positions. Testing the two extremal
points therefore decides equality with this hull. A raw cube
maps to a product of sets of attainable slot values, and
the preimage of a logical cube is a product of the specified
fibers with the unrestricted blocks. Thus one must also check
that each required fiber is a cube. For an increasing block this
means its list of terms of the required sign has just one
member. No remaining mark can be pinned, since each has
$V_i\ge2$. The pins are all in side blocks.

\subsection{Choosing side questions}

While an incompatible outcome exists, begin a stage with the
weighted list of Theorem~\ref{th:aggregate}. Keep the same
upper function $u$ as reference during this stage. Give each
side slot its unused price $p_i$ and retain every initial
negative term of $E$ that avoids the ones seen in the stage.
At a term use its initial fractional multipliers and marked
price factors, but include in its price exponent only the unused
prices on its positions. In particular, the list need not be
minimal after an answer.

Pick an untested side position of maximum incident weight.
There is a positive term of the initial $E$ still consistent
with all answers since $u$ is still attainable. This term
must meet every retained negative term at an untested position.
Hence the chosen position gets at least a $1/a$ fraction of
total weight. A direct disjunction is evaluated predicting
zero throughout, with a charge on a one. A different position
decrements its unused price by one, halving the incident
weight and incurring one side charge. If its unused price
is now zero, request the block immediately. Otherwise repeat
the selection. A completed one discards every incident term.
A charge therefore leaves a fraction at most $1-1/(2a)$
of the previous weight. All payments for a nondirect block
have been made before its request, even if interrupted.

After a completed answer, restrict the original gate to the
completed side values. Compare upper functions on the same
mark positions, ignoring unused coordinates. On a strict
decrease start afresh, losing any unused credit for partial
payments. If there is no incompatible outcome for the current
upper function, proceed to the terminal step. Both tests use
the signed lists and the finite procedures of Section~\ref{sec:phase}.
A previously relevant side slot might still carry weight in
an old list after it becomes irrelevant to the current
function. It can be queried using its original plan.

\begin{lemma}\label{le:charge}
There are at most 64 stages making charges. For any final
outcome $h$ still possible at the end of such a stage, with
support $J$, its stage used at most
\begin{equation}\label{eq:stage}
                   2aQ\big(9\log(2048kv)-K(J)\big)+1
\end{equation}
side charges. At an interrupted history the same assertion
with $K(J)$ replaced by zero suffices.
\end{lemma}
\begin{proof}
While the upper function stays $u$ and an incompatible
$h'$ remains attainable, choose a side assignment realizing it.
Take $S$ in Lemma~\ref{le:discriminate}. The fractional cover
at this index still has multiplicity at least one on terms
avoiding all completed ones. Indeed the assignment lies below
some original maximal point of $A_S$, and each covering term
there is retained. Unused price factors are at least one.
The remaining weight is therefore at least
\[
                2^{Q\max(K(T),K(\supp h'))}.
\]
Just before the last charge, $h$ is still possible. If it is
incompatible with the stage's $u$ use $h'=h$. Otherwise
its support equals $T$ and we use any still possible
incompatible outcome. In either case the above weight is at
least $2^{QK(J)}$. Now use~\eqref{eq:aggregate} and
$(1-1/(2a))^{2a}\le1/2$. Allowing the last charge gives
\eqref{eq:stage}. For an interrupted prefix use the bound
one on weight before a charge, also covering a direct probe
that is in progress.

For the number of stages, upper functions decrease pointwise
at restarts. Two successive distinct ones use at most six
variables together, so the drop in uniform mean is at least
$1/64$. A stage needs a nonzero upper function. This yields
the asserted bound, also counting a last stage that ends
without a drop.
\end{proof}

\subsection{Terminal evaluation}

With no incompatible outcomes there is either one remaining
table or a choice of two. Indeed all have the same support
and full coefficient as the new upper table, and they lie
between the bottom and upper tables. Apply Lemma~\ref{le:interval}.
In case of two tables, find a word on their common support
where they differ. The corresponding row is an increasing
$k$-DNF $B$ of the remaining side slots. Its value determines
the table, since the two are ordered. This reduces the terminal
task to a gate on the common support and at most one additional
input $B$. These at most four inputs have disjoint raw blocks.
Use the ordinary side plan with computed charge $m$
bounded by~\eqref{eq:plain} for $B$ when present. If no mark
survives, the same rule can directly handle the side alone.

Enumerate the evaluation trees on these at most four slots with
no repetitions. For a path let $u_*$ be the sum of the fees for
marks requested, $m_*$ be $m$ if $B$ is requested and zero
otherwise, $p$ the preceding stage charges in total, and
$t_0$ the preliminary failure charge, either zero or one.
Choose a tree minimizing the maximum value of
\begin{equation}\label{eq:bill}
                   u_*+\ceil{\frac{p+t_0+m_*}{D}} .
\end{equation}
One may equivalently minimize the maximum of $D u_*+m_*$
before including the common side charges and rounding.

\begin{proposition}\label{pr:finish}
The minimum maximum in~\eqref{eq:bill} is at most $C$.
\end{proposition}
\begin{proof}
In the remaining composition apply the path part of
Lemma~\ref{le:weighted} to all its blocks, including the
row if present. Completed side values can be realized
simultaneously in the original composition, and a remaining
chain row can also be pinned to a literal. Hence on some
logical evaluation tree every path has product of block costs
at most $v$.

Consider a path of this tree. Put $q=C-u_*$. If no mark is
requested then $q\ge3$. For one request $q\ge1$ by the
preliminary step. For two or more, each requested mark satisfies
$K_i\le9\log V_i-4$, so the product bound gives
$u_*\le9\log v-8<C-1$ by~\eqref{eq:C}. Thus $q\ge1$
in every case. When $B$ is requested we also have
\[
                     9\log V(B)\le 9\log v-u_*<q+7.
\]

Every final table uses all positions of the common marked
support. Thus $u_*$ is at most $K(J)$ in each earlier instance
of~\eqref{eq:stage}, using any side assignment in the terminal
cell. Set $b_0=128+9\ceil{\log k}$. By~\eqref{eq:C} and
Lemma~\ref{le:charge},
\[
 \begin{split}
        p&\le64\big(2aQ(q+b_0)+1\big),\\
        m_*&\le 2k(q+b_0).
 \end{split}
\]
Since $q,b_0\ge1$ and $a=16k$, this gives
$p+t_0+m_*\le Dq$ with $D=2000aQb_0$.
This proves the bound on the particular tree and hence on the
computed minimum. For an interruption before the terminal step
use $u_*=m_*=0$ and the interrupted bound of Lemma~\ref{le:charge}.
\end{proof}

\subsection{The explicit tree}

\begin{proof}[Proof of Theorem~\ref{th:three}]
Use Proposition~\ref{pr:recovery}, and let $r_*$ be the
recovered height. Set the common horizon to the smaller of $n$
and
\[
              3\big(9D^{r_*}\ceil{\log s}+\ceil{\log(2/\eps)}\big)
                        \le L .
\]
We can further cap the horizon by the number of relevant
coordinates. In a width-gate plan enumerate side histories
only through this many instructions. One instruction is a
direct disjunction or a fully paid side request. Virtual
decrements are computed between instructions and use no
branching. Except for answers available from the preliminary
check, each instruction at a fresh slot needs a fresh bit.
An instruction using only earlier answers can be assigned a
distinct bit of that check, since its block is disjoint from
the other slots. Thus stopping at this instruction limit
cannot interrupt a local plan before the corresponding number
of raw probes. Replaying a plan with an initial record is
equivalent to following its usual path with some answers
already supplied. The horizon counts all distinct tests,
including the recorded ones. Nothing is charged for replay.

At each width gate use the maximum of one, the successful
preliminary fee if present, the computed terminal fees
and the fees at interrupted histories. By
Proposition~\ref{pr:finish} this satisfies~\eqref{eq:fees}
at the required scale. The bookkeeping also permits the
smaller local scale obtained by taking the maximum of the
marked scales and $D$ times the side scales, provided it is
at least $D$. Computing actual scales from the bottom up and
marking in order of decreasing scale gives no larger scale
than $D^{r_*}$ at the root, by the monotone update in
Proposition~\ref{pr:recovery}. A recognized chain resets its
scale to one. All other steps use the prior scaled rules of
Section~\ref{sec:compare}.

All operations at a history are polynomial in $n,s$ for
fixed $k$. In particular there are polynomially many
decrements, and we only need a constant number of slots in
the terminal minimization. Terminal ordinary plans can be
replayed without listing their histories. The signed lists
needed at a node, including lists for substituted blocks,
have length at most $s$ since the corresponding functions
are restrictions up to renaming. In a substitution the
products enumerated for a term are distinct, as are their
lifts from different terms. An inserted plan is computed
once and can be shared during planning. The recovered
expression and the nonplanning work are bounded as in
Proposition~\ref{pr:recovery}. The additional work is
$2^{O(d+L)}\poly_k(n,s)$.

Finally, recursively expand the chosen instructions to raw
tests and copy every occurrence of each continuation. At an
unresolved cutoff use zero. The bound on mistakes at the root
is at most $9D^{r_*}\ceil{\log s}$ by~\eqref{eq:fees}.
A constant target can be returned immediately. When all
relevant bits have been read use the exact answer.
Lemma~\ref{le:tail} bounds the unresolved mass by $\eps/2$.
The work of replaying a path through the plans is polynomial
in their total description and the horizon. Each call either
reads a fresh position of its block or follows earlier tests
in that block. At a gate distinct requested blocks are
disjoint and a dominant test uses just one continuation.
The preliminary pins are raw questions with at most one
restart at a gate. Thus even input records with old answers
need only polynomial work per visited expression node.
Copying up to $2^{L+1}$ tree nodes fits the claimed total time.
The output uses ordinary tests with no reference to the oracle.
\end{proof}

\section{Examples and limits}\label{sec:examples}

\subsection{Signed sparsity can replace a much larger leaf bound}
For $p,m\ge2$, take $p$ disjoint copies of
\[
      H_m=(x_1\lor\cdots\lor x_m)\land(y_1\lor\cdots\lor y_m)
\]
and form their OR. This is an increasing $2$-DNF. Each
$1-H_m$ has an expansion with three cubes, adding the two
zero-group indicators and subtracting their product.
The whole target therefore has an expansion with at most
$1+3^p$ summands.

\begin{proposition}
The minimum exact leaf count in this example is at least $2m^p$.
\end{proposition}
\begin{proof}
For the AND of disjoint disjunctions of lengths $a,b\ge1$
the cherry minimum is $\min(a,b)$. If one length is one
the function is a chain. Otherwise testing a bit in the
first disjunction leaves a disjunction on one side and the
same problem with lengths $a-1,b$ on the other. The two
children are live. The analogous choice on the second
side gives the asserted minimum by induction.
The cherry minimum of a disjoint OR is at least the product
of the two block minima~\cite[Lemma~6.1]{Substitution}.
Iterate and use two leaves per cherry.
\end{proof}

Taking $m=2^p$ gives a superpolynomial exact size in the
combined dimension and signed sparsity bound. The prediction
task in Theorem~\ref{th:levels} allows uniform error. This example
separates parameters and makes no assertion that prediction
at fixed error is difficult.

\subsection{The three-input condition changes the height}

For $m\ge5$ define
\[
 G_m(x,y)=\ind[|x|\ge4]\ \lor\
                  \bigvee_{i=1}^m (x_i\land y_i).
\]
Starting with one literal at level zero, put disjoint copies of
the preceding level at all private positions $y_i$ and use fresh
center variables $x_i$. Call the result at level $t$ the function
$G_{m,t}$. We compare heights in reduced expressions after
irrelevant and constant inputs have been removed.

\begin{proposition}\label{pr:height}
For $3\le d<2m$ and $t\ge1$, $G_{m,t}$ has height one
under Definition~\ref{def:syntax} at $k=4$.
For any fixed width bound $k'\ge4$ every representation using
the rule of~\cite{Width} allowing only one simultaneously
relevant mark has height
at least $\ceil{t/(k'-1)}$. No width-two representation of the
same grammar exists in this arity range.
\end{proposition}
\begin{proof}
At every copy mark all the private positions. Four selected
centers already force the result, so at most three marks
can be relevant. Paths leave the recursion by an unmarked
center slot or end at a literal.

We verify the rigidity needed for the opposite bound.
No variable is dominant, since in the pair $x_j,y_j$ one
cannot replace $x_j$ by a variable from another pair. The
gate has no proper module with at least two members. Indeed,
if the module contains $x_i$ but not $y_i$, the crossing term
$x_i y_i$ means that every positive term of the module can
be used with $y_i$ alone. The only such term is $x_i$.
If it contains $y_i$ but not $x_i$, every quotient term
through the representative can be used with $y_i$.
Thus the only such quotient term uses the representative and
$x_i$. There can be no fully internal positive term, and no
other private pair can cross this boundary. This forces a
singleton again. A remaining candidate module is a union of
whole pairs. If nonempty and proper it has a fully internal
positive term and a crossing positive term on four centers.
A fully internal term requires a singleton representative
term in the quotient, ruling out the crossing term.

The layered-module argument of~\cite[Section~9]{Width} now
applies. We recall why. A dominant variable would give a
dominant position on contracting each root block to an
appropriate pivotal edge. A module meeting more than one
root block can be enlarged to the union of the blocks it
meets, by the crossing rule. On collapsing blocks this gives
a module of $G_m$, so the union must be the full set. If an
enlargement occurred, the last crossing would express the
whole function as an AND or OR of the last block and a
function on its complement, giving a dominant slot after
collapse. A proper module therefore lies in one root block.
Inside that block the same argument applies, using an active
exterior. Consequently the only proper nonsingleton modules
are whole descendant blocks.

Any displayed substitution splits at such a block, and both
factors are again trees of these layers with literals at the
remaining boundary positions. No such tree with at least
one layer can reduce to a dominant test or a small gate.
It follows by induction that each bare gate in a reduced
expression groups together full layers, stopping at some
frontier of slots. Both signs have terms of length at least
two through each position of $G_m$. A positive term of length
four exists, and the set of all $m$ centers is a minimal
negative term. In particular even one layer cannot be
represented as a bare width-two gate, and grouping layers
only increases the possible lengths by substitution.
This also excludes height zero at $k=4$, since marking
all inputs of any such bare gate is impossible.

If a frontier slot passes through $b$ layers, extending
terms through that slot gives a term of length at least $b+1$
in either orientation. Thus $b\le k'-1$ at any bare gate.
Consider its frontier slots reached along private positions
only. There are at least $m$ such slots and any two occur
together in a negative term. At their first divergence choose
both relevant private positions in the negative term that sets
all other centers low and both private bits low. This is minimal
by the private pairs. Extend through the preceding and subsequent
levels using negative terms through the required positions.
Under the one-input rule at most one of these frontier slots
can be marked. Indeed, fixing the other inputs at the extremal
word of a negative term leaves all its marked members essential.
Choose an unmarked private continuation at each successive
gate. The resulting path crosses $t$ layers, at most $k'-1$
per gate, and pays at each gate.
\end{proof}

A leaf upper bound is
\[
         s_0=2,\qquad
         s_t=\binom m4+\sum_{j=0}^3\binom mj s_{t-1}^j .
\]
Test centers in order until the fourth one or exhaustion.
In the latter case evaluate the disjunction of the selected
children. Copying every continuation costs at most the product
of the corresponding sizes. Thus $\log s_t=O(3^t\log m)$ and
$\log n=O(t\log m)$. Taking $m=5^t$ gives $\log(ns_t)=o(m)$,
so even a logarithmic small-gate limit can be much less
than $2m$.

\subsection{Comparison with a bound from fractional sensitivity}

The companion partial-list learner~\cite[Theorems~1.1
and~1.3]{Partial} uses the parameter
\[
          \kappa(f)=\max_\rho \min_x \operatorname{fbs}(f_\rho,x).
\]
Here the maximum is over restrictions and the minimum over
the remaining cube. At a point $x$, fractional block sensitivity
is the greatest total weight of sensitive blocks with nonnegative
weights and load at most one on each position. A block is sensitive
if flipping it changes the value. That learner gives polynomial
time when $\kappa$ is bounded, and also for fixed-height formulas
on disjoint inputs with bounded $\kappa$ at each gate. Its
application to fixed threshold degree uses the result of
Kothari et al.~\cite[Theorem~7]{KKWY}. We check both parameter
conditions for our layered example.

\begin{proposition}\label{pr:packing}
For an integer $w\ge2$, if $t\ge b+w$ with $b=\ceil{\log_3 w}$,
then $\kappa(G_{m,t})\ge w$. For each fixed $w$, any
increasing formula on disjoint inputs for $G_{m,t}$ with
$\kappa<w$ at each gate has height at least
$\ceil{t/(b+w-1)}$, counting every gate.
\end{proposition}
\begin{proof}
At each of $b$ layers fix exactly three centers high and the
others low. This gives a disjunction of $3^b$ descendants.
Keep $w$ and turn off the rest. At each of the next $w$
layers on a retained branch keep one center free and all
others low. This computes the AND of that center and its
private child. Pin the final private children high.
This gives the OR of $w$ disjoint ANDs of length $w$ used
in~\cite[after Theorem~1.3]{Partial}. At a false input each of the $w$ groups supplies
a disjoint sensitive block of its missing bits. At a true
input take, for each of the $w$ indices, the bits at that
index in all satisfied groups. These are $w$ disjoint
sensitive blocks again. Unit weights suffice.

For the formula assertion, remove constants, irrelevant slots
and projections. Each nontrivial child block is a module, so
the rigidity argument in Proposition~\ref{pr:height} still
applies. At any gate consider the nearest frontier slot reached
along private positions only. If its layer distance were at
least $b+w$, that gate itself would allow the same restriction.
Indeed the entire private recursion down to that depth lies
within the gate. One can fix further descendants to the
required constants using their extreme inputs. This contradicts
the gate bound. Continue through such a nearest slot. Each
step now advances at most $b+w-1$ layers, proving the claim.
\end{proof}

This comparison concerns sufficient parameters. It gives
no lower bound on the actual running time of the other learner.

\subsection{Why the coefficient test stops at three}
On four marks the increasing table
\[
           y_1y_2y_3\ \lor\ y_4(y_1\lor y_2\lor y_3)
\]
depends on every mark. Its full coefficient is $1-4+3=0$.
Thus a change of support need not be registered by that
coefficient. This is a failure of the test and gives no
lower bound on other learners.

There are also increasing functions with small ordinary trees
that require large arity for this grammar at every fixed width
and every marking. The cyclic example of
\cite[Proposition~8.1]{Graph} accepts every set of size above
$a$ and exactly those sets of size $a$ that are not consecutive
cyclic intervals. For $m\ge3a$ and $a$ growing on the order of
$\sqrt m$, it has a tree of size at most $(m+1)^{a+1}$, neither
a dominant input nor a proper module, and unbounded width
in both orientations. Hence the leaf promise in the open
problem does not suffice for Theorem~\ref{th:three}.
This example itself has threshold degree at most two, as shown
in~\cite[Section~6.1]{Partial}. It is covered by that learner.

\section{Verification and the remaining question}\label{sec:checks}

\subsection{Finite checks}
The experiments use exact integer or rational arithmetic.
Here are several checks of the distinctions used in the proofs.

\begin{enumerate}
\item For the first learner we checked the alternation thresholds
and the maximal points of the penultimate level on every
restriction of every three-bit table, using the direct longest
chain recursion as reference. We also tested all 256 outer
truth tables on three overlapping increasing DNFs on six
positions. In 28 cases the shortened tree had nonzero error.
All errors were within the stated tolerance $1/8$.
On a twelve-variable XOR of two increasing $2$-DNFs the
learner used 3,181 distinct queries. The 84-leaf tree made
239 errors on 4,096 words.

\item For the second learner we checked every increasing truth
table on at most five positions with $k=d=3$. With the minimum
exact leaf count supplied, all 7,780 targets were learned
exactly at tolerance $1/8$. The test compared the output
on all 245,472 words. It allows larger output trees.

\item A separate test computes the optimum over all next raw
queries for each of 3,325 compositions with four logical slots.
It checks both the logical comparison and the version with
two separate bits for a weak input. The latter changes the
minimum weighted zero-leaf count in 1,368 cases.
The 3,667 full plan tests include 603,136 input evaluations.
There are also 284 shorter executions checking interruption.

\item To see why fractional covers occur, write $j$ for the
number of selected bits among three side positions. On two
marks $y,z$ take
\[
   [j=3]\lor (y\land [j\ge2])\lor(y\land z\land[j\ge1]).
\]
The coefficient on $\{y,z\}$ changes from its upper value
precisely at the three singletons. The terms available to cover
them are the three single zero pins. Each covers two points,
so the fractional optimum is $3/2$ and the integral one is two.
The implementation gives multiplicity $1/2$ to each.
For an oracle test, disjoin $w\land(z\lor[j\ge2])$ and replace
each mark by majority on its own three bits. Starting with
membership access alone, both orientations used a nonintegral
cover. The dual run reversed the gate. Both complete trees
have 104 leaves and both shortened versions have 92 leaves,
making 12 errors on 1,024 words.

\item With $m=4$, a four-center gate followed by four private
three-bit majorities used 5,846 distinct membership queries.
The learner marked all four private positions. Its shortened
tree of depth ten with 264 leaves has uniform error $7/256$
at tolerance $1/8$. In the shortening tests we take the first
depth where the exact mass of unfinished paths is at most
half the tolerance. That mass only decreases with depth, so
one can find the depth by binary search within the original
limit. Separate tests on two layers with three centers and
threshold three have 21 raw bits and reduce the computed
height from two to one.
\end{enumerate}

These finite tests are separate from the proofs of the
asymptotic guarantees.

\subsection{Formal scope}
The Lean~4 development proves the weighted interpolation
theorem for natural-number prices, with a general ring for
the signed sum. It includes the finite difference argument,
the count of colorings, the construction of the cover and
the explicit exponent of Theorem~\ref{th:interp}.
Other checked results include the ternary table calculation,
the last-level count with the original exponent, and the
aggregate inequality given the zero-leaf and individual
cover estimates. The sharper count in
Proposition~\ref{pr:linear} and the comparison in
Proposition~\ref{pr:packing} are written proofs. The algorithms for recovery,
the constructions of the two learners and their full
complexity and accuracy analyses are proved in the text.
There is no claim of an end-to-end formalization.

\subsection{Remaining question}
For the first learner the cost of searching small words and
the bound on errors in a stage both use bounded width.
For the second learner the change of coefficient must
distinguish a sufficiently costly set of potentially active
inputs. A wider class would require controlling this step
and the size of the terminal choice. Neither argument gives
polynomial total time for every increasing target in
\cite[Section~4]{Problem}.

\subsection*{Contributions}
Nazeeh Abdul-Hadi selected the problem and directed the
constructive focus, verification goals and preparation of
reproducible publication materials. An AI assistant developed
the proofs, programs, formalizations and text. Separate AI
reviews of the arguments and code were internal checks.
This preprint has not been refereed.

\end{document}